\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\IfFileExists{lmodern.sty}{\usepackage{lmodern}}{}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[left=1in,right=1in,top=0.90in,bottom=0.94in]{geometry}
\usepackage{graphicx,xcolor}
\usepackage[font=small,labelfont=bf,labelsep=period]{caption}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Four ground energies determine three calibrated pulse axes},pdfauthor={Mark Gladden - Astra models},pdfsubject={Inverse spectral problems}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\SO}{SO}
\DeclareMathOperator{\SU}{SU}
\newcommand{\E}{\mathcal E}
\newcommand{\M}{\mathcal M}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\pa}{\partial}
\newcommand{\Id}{\mathbf 1}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert}

\title{Four ground energies determine three calibrated pulse axes}
\author{Mark Gladden - Astra models\\[2pt]\small EQP.ai research laboratory}
\date{}
\begin{document}
\maketitle
\begin{abstract}
On the round two-sphere consider three labelled, disjoint radial SU(2) pulses with known profiles, small positive strength $\alpha$ and known scalar energy zero. We recover their oriented unit axes up to one proper rotation from four ground energies. Three fixed, reflection-even scalar potentials determine the Gram matrix, including at singular configurations. A fourth potential with a relative quarter-period phase distinguishes the two orientations when they are distinct. Four is minimal among continuous real observations: the orbit space is a three-sphere. If each entire potential has sup norm at most $d$ and each answer has adversarial error at most $\eta$, the worst-case unsquared axis error is of order $\min\{1,\sqrt{\eta/(\alpha^3d^2)}\}$ for small $\alpha,d>0$. The same four probe shapes attain this rate. Nearly collinear mirrors give the lower bound even for arbitrarily many adaptive queries.
\end{abstract}

\section{The measurement and the orbit}
Two orthonormal frames that differ by a reflection have the same three mutual angles. A scalar potential even in longitude cannot distinguish these frames in the model below, however accurately its ground energy is measured. The question is whether one can design actual scalar potentials that measure the missing orientation as well as the three angles. For nearly parallel axes a second question becomes important: how much axis error is consistent with a small energy error?

Use polar angle $t$ and longitude $\phi$ on the unit round sphere, with metric $\mathrm dt^2+\sin^2t\,\mathrm d\phi^2$. On the trivial Hermitian bundle $S^2\times\C^2$, write $D_X=\mathrm d+A_X$, where
\begin{equation}
 A_X=i\alpha\sum_{j=1}^3 f_j(t)S_j\,\mathrm d\phi,
 \qquad S_j=n_j\cdot\sigma,\qquad X=[n_1\ n_2\ n_3].
 \label{eq:model}
\end{equation}
Here $\sigma$ denotes the Pauli matrices, with $\sigma_1\sigma_2=i\sigma_3$, and each $n_j\in S^2\subset\R^3$. The known nonzero functions $f_j\in C_c^\infty(0,\pi)$ take values in $[0,1]$. Every point of one support lies strictly to the left of the next support in label order. Thus \eqref{eq:model} vanishes near the poles and defines a smooth connection. The positive common strength $\alpha$, the metric, the labels, and the energy zero are fixed. The only scalar potential is the one imposed by the observer. The returned number is
\[
 E_X(V)=\inf\operatorname{spec}(D_X^*D_X+V\Id),\qquad V\in C^\infty(S^2;\R).
\]
No eigenfunction, response derivative or spin-resolved energy is observed.

The physical loss used below is
\begin{equation}
 \rho([X],[Y])=\min_{Q\in\SO(3)}\norm{X-QY}_F.
 \label{eq:rho}
\end{equation}
Indeed a gauge transformation between two connections of the form \eqref{eq:model} has $\pa_t U=0$ because both $t$-components vanish. On a pulse-free strip its $\phi$-derivative also vanishes. Such a gauge is constant, and conjugation by constant $\SU(2)$ induces exactly $\SO(3)$ on the axes. The labels and the spatial coordinate frame of the probes are not quotiented out. Equation \eqref{eq:rho} measures the axis error after that common rotation; it is not a connection norm minimized over arbitrary spatial gauges.

Write $G=X^\top X$, $g=(G_{12},G_{13},G_{23})$, and $\chi=\det X$. Put
\[
 \E=\{G\succeq 0:\ G_{jj}=1\},\qquad
 \M=\{(G,\chi):G\in\E,\;\chi^2=\det G\}.
\]
All such pairs are realized by taking a square root and, if needed, a reflection. Equality of Grams gives an isometry between the column spans. If their rank is three, matching determinant signs make that isometry proper. In smaller rank its action on the unused orthogonal complement can be chosen to make the extension proper. Hence $(G,\chi)$ classifies the orbits. The resulting continuous bijection from the compact orbit space to $\M$ is a homeomorphism. We write $E_{G,\chi}$ for the same energy.

The map $R(t,\phi)=(t,-\phi)$ pulls the connection to $A_{-X}$. Therefore
\begin{equation}
 E_{G,\chi}(V\circ R)=E_{G,-\chi}(V).
 \label{eq:R}
\end{equation}
Even an unlimited collection of reflection-even scalar loads is insufficient when $G$ is positive definite.

\paragraph{Relation to earlier results.}
\emph{Chirality signs from two scalar ground energies on the sphere} \cite[\S9.1, p.~7]{prev} announced calibrated four-query orbit recovery. Its Theorem~1 determines a sign without exact profiles under quantitative oriented-profile conditions; its two-probe contrast already has cubic strength and quadratic load dependence \cite[\S\S5,7]{prev}. Here we prove the announced branch and derive the worst-case axis error.

Jones et al.\ \cite[Eqs.~(1), (2), (5)]{jones} give three pairwise photon-interference visibilities and a partially bunched three-photon probability. With Bloch vectors $r_i=\alpha n_i$, their formulas yield $\alpha^2g$ and $\alpha^3\chi$ by affine combinations. Those statistics are not ground energies. Gram and determinant data also occur in rigid-body recovery \cite[\S4.2]{rigid}, \cite[\S4.3]{psb} and invariant theory \cite{dhont}; Schmidt \cite[App.~B]{spin} describes the two orientation sheets excluding collinear triples. Smooth and analytic factorization through invariant generators are classical \cite{schwarz,mather,luna}. For alignment, see \cite[Thm.~1, Ex.~2, Rem.~1]{acj} for orthogonal transformations and \cite[Thm.~20]{metric} for bi-Lipschitz proper-rotation coordinates using the square-root Gram and, for square matrices, a signed least singular value rather than the determinant.

Spin chirality enters Hall transport \cite{tatara}, ring currents \cite{ring}, and a cubic electron-mediated three-spin energy \cite[Eqs.~(5), (25)]{pan}. Other inverse data include dynamical responses \cite{by}, boundary waves \cite{kop}, and the first eigenvalue of a scalar Sturm--Liouville operator under varying point perturbations \cite[Thm.~4.1]{zhao}. None of these measurements is the four fixed scalar-loaded ground energies studied here.

\section{The four probes and the guarantees}
Use $\sin t\dd t$ as radial measure and $\mathrm d\phi/(2\pi)$ as angular measure. On the regular angular-frequency-one domain put
\[
 L=-\frac1{\sin t}\pa_t(\sin t\,\pa_t)+\csc^2t,\quad
 T=L^{-1},\quad B_j=2f_j\csc^2t,\quad D=\sum_j f_j^2\csc^2t.
\]
Choose $h_j=f_j$, or choose nonnegative smooth nonzero $h_j$ compactly supported in $\{f_j>0\}$. In either case $h_j f_j$ is nonzero, and $h_j f_k=0$ for $j\ne k$. Set
\begin{align}
 W_{ij}&=\sqrt2\,L(h_i+h_j)\cos\phi &&(ij=12,13,23),\notag\\
 W_{\mathrm o}&=\sqrt2\big[(Lh_1)\cos\phi-(Lh_3)\sin\phi\big].\label{eq:W}
\end{align}
These scalar functions vanish near both poles. For a common real multiplier $\delta$, let $F(G,\chi)=(E_X(\delta W_q))_{q=12,13,23,\mathrm o}$. The calibration values used in the proof come from the known model, not additional queries to the unknown system.

Figure~\ref{fig:loads} shows a concrete choice of these potentials. On the third support the fourth load uses $-\sin\phi$, not $\cos\phi$; there is no load on the middle support in that reading.
\begin{figure}[tbp]
\centering
\includegraphics[width=\linewidth]{art/four-loads.pdf}
\caption{The four scalar probes for $h_j=f_j=\exp(1-1/(1-x_j^2))$ on $|x_j|<1$, zero outside, with $x_j=(t-j\pi/4)/(\pi/12)$. Shading marks the three supports. The curves are the cosine and sine coefficients in~\eqref{eq:W} before multiplication by $\delta$. The derivatives produce sign changes even though the profiles are nonnegative. The plotted samples do not certify a load bound.}
\label{fig:loads}
\end{figure}

\begin{theorem}[Fixed-load recovery]\label{t:four}
There are $a_0,\delta_0,c,C>0$ depending only on the profiles and probe shapes such that, for $0<\alpha<a_0$ and $0<|\delta|<\delta_0$, one has
\begin{equation}
 cD_*\le\norm{F(G,\chi)-F(H,\psi)}_\infty\le CD_*,
 \quad D_*=\alpha^2\delta^2\norm{g-h}_\infty+\alpha^3\delta^2|\chi-\psi|,
 \label{eq:inv}
\end{equation}
where $h$ lists the off-diagonal entries of $H$. The first three readings determine $G$; all four determine the proper-rotation orbit on all of $\M$. No three continuous real observations of the orbit can do so. This last obstruction also applies when the entire three-answer transcript depends continuously on the orbit.
\end{theorem}

\begin{theorem}[Worst-case axis error]\label{t:minimax}
Allow any smooth real $V$ of total norm $\norm V_\infty\le d$. Each answer may differ from $E_X(V)$ by at most $\eta\ge0$. Let $\mathcal R_*$ be the infimum, over procedures returning an orbit, of the supremum over true orbits and legal answer rules of expected loss \eqref{eq:rho}. Expectation is over any internal randomization. For all sufficiently small positive $\alpha,d$,
\begin{equation}
 c'\min\!\left\{1,\sqrt{\frac{\eta}{\alpha^3d^2}}\right\}
 \le\mathcal R_*\le
 C'\min\!\left\{1,\sqrt{\frac{\eta}{\alpha^3d^2}}\right\}.
 \label{eq:risk}
\end{equation}
Four fixed queries suffice for the upper bound. The lower bound permits any number of queries and arbitrary adaptive selection, with no continuity assumption on the policy.
\end{theorem}

The two small parameters can vary independently within a fixed sufficiently small rectangle. Neither the endpoints nor a certified numerical rectangle are asserted. In particular $\delta$ is a multiplier, not the norm of a derivative-shaped control. To meet a budget $d$ one takes $\delta=d/M$ with known $M\ge\max_q\norm{W_q}_\infty$, $M>0$. The proof first isolates the four response coefficients, then shows that their remainders are uniformly small after differentiation in Gram coordinates. The noise lower bound instead requires an upper bound on the orientation response of \emph{every} allowed scalar load.

\section{An analytic extension across singular Gram matrices}
Choosing physical axes as square roots of $G$ introduces singular derivatives at the elliptope boundary. The following device avoids differentiating that choice.
\begin{lemma}\label{l:cl}
On a fixed complex neighborhood of $\E$ there are holomorphic functions $a_0(\alpha,s,G;W)$ and $a_3(\alpha,s,G;W)$, for small complex $\alpha,s$, such that on physical points with real parameters
\begin{equation}
 E_{G,\chi}(sW)=a_0(\alpha,s,G;W)+i\chi a_3(\alpha,s,G;W).
 \label{eq:invar}
\end{equation}
Here $W$ is real and fixed. For $\norm W_\infty\le1$ the parameter neighborhood and the bounds are uniform in $W$. The scalar coefficient is even in $\alpha$ and the top coefficient odd, starting at order $\alpha^3$. At $s=0$ the energy is independent of $G,\chi$.
\end{lemma}
\begin{proof}
Let $\mathcal C_G$ be the Clifford algebra on three generators with $c_ic_j+c_jc_i=2G_{ij}$. Its eight-dimensional exterior vector space has basis $e_I$ over the ordered subsets $I$. Left multiplication by $c_j$ in this basis is wedge multiplication by $e_j$ plus contraction by $G(e_j,\cdot)$. The contraction on an elementary wedge deletes its $k$th vector $e_l$ with coefficient $(-1)^{k-1}G_{jl}$. These matrices depend polynomially on the free entries of $G$. This description remains valid for singular forms: ordered products span by the relations, and their actions on $1$ have the corresponding exterior basis vectors as top-degree parts, so they are independent.

With $P_\phi=-i\pa_\phi$, consider on $H^2(S^2)\otimes\mathcal C_G$
\[
 \widetilde H=-\Delta I+\alpha\sum_j B_j c_jP_\phi
                 +\alpha^2D I+sW I .
\]
The displayed expression with $c_j$ replaced by $S_j$ is precisely $D_X^*D_X+sW$ because distinct supports do not intersect. The first-order terms are supported away from the poles and bounded from $H^2$ to $L^2$ uniformly for $G$ in a bounded complex neighborhood of $\E$. The free Laplacian has eigenvalues $0,2,\ldots$. On $|z|=1$, its resolvent is bounded from $L^2$ to $H^2$. Thus for small $\alpha,s$ the resolvent of $\widetilde H$ has a uniformly norm-convergent Neumann expansion there, including uniformly over the multiplication operators $\norm W_\infty\le1$. Define the isolated spectral first moment
\[
 M_1=(2\pi i)^{-1}\oint_{|z|=1}z(z-\widetilde H)^{-1}\dd z .
\]
The associated Riesz projection has rank eight by continuity from zero, so $M_1$ has rank at most eight. It is holomorphic also in trace norm: differences have rank at most sixteen, their directional derivative has the same bound by norm closure, and the first-order remainder has rank at most thirty-two. For such a remainder the trace norm is at most thirty-two times the operator norm.

The spatial partial trace of $M_1$ is therefore holomorphic. It commutes with right Clifford multiplication, since the resolvent does, and so is left multiplication by an element $a=\sum a_I e_I$. Indeed a map commuting with right multiplication sends $b$ to its value on $1$ times $b$. Evaluation on $1$ extracts the coefficients with no division by $\det G$.

For a physical frame the representation $\pi_X(c_j)=S_j$ takes the contour expansion to the one for the physical operator. More explicitly, it acts on the finite internal algebra of each spatial operator coefficient; norm convergence is preserved. For the trace-class moment these coefficient maps and the spatial partial trace commute by finite-dimensional linearity. The normalized spin trace $\tr_2=\tr/2$ kills grades one and two. The top basis vector is
\[
 \omega=c_1c_2c_3-G_{12}c_3+G_{13}c_2-G_{23}c_1,
 \qquad \tr_2\pi_X(\omega)=i\chi .
\]
The physical cluster has rank two. The antiunitary $i\sigma_2$ times complex conjugation squares to $-I$ and commutes with the operator for real scalar loads. Its two eigenvalues coincide. They are the lowest, since $D_X^*D_X\ge0$, $|s|\norm W_\infty<1$ and no other eigenvalue is enclosed. Half the trace of the moment is thus the actual ground energy. This proves \eqref{eq:invar} with $a_0=a_\varnothing$, $a_3=a_{123}$. For real positive-definite $G$ both orientations are physical, so their mean and difference show that $a_0$ and $i a_3$ are real. Continuity gives reality at the boundary.

The grade involution sends each generator to its negative and interchanges the operators at $\alpha$ and $-\alpha$; its scalar part is unchanged and its top part changes sign. Reaching grade three requires three linear factors in $\alpha$. At $s=0$ angular sectors decouple. The constant-angular sector is the scalar radial Laplacian plus $\alpha^2D$; its lowest spatial eigenvalue already accounts for the entire small cluster. At $\alpha=0$ there is no internal dependence at any load. All assertions persist up to the singular Gram boundary.
\end{proof}

\section{Response of the actual four potentials}
Write $W=\operatorname{Re}(w(t)e^{i\phi})$, as in \eqref{eq:W}. Rotation by $\pi$ in longitude sends $W$ to $-W$, so its first-moment coefficients are even in the multiplier $\delta$. At zero load let $p_\alpha$ be the positive normalized radial ground function and $\lambda_\alpha$ its eigenvalue, both independent of the axes and even analytic in small real $\alpha$. In particular $p_0=1/\sqrt2$. Put $B=\sum_j B_jS_j$, $z=wp_\alpha$, and let
\[
 R_\pm=(L\pm\alpha B+\alpha^2D-\lambda_\alpha)^{-1}.
\]
These are the resolvents on the two angular sectors reached by one application of $W$. The coefficient of $\delta^2$ in the energy is
\begin{align}
 -\tfrac14\tr_2\big(\ip{z}{R_+z}
             +\ip{\bar z}{R_-\bar z}\big)
 =-\tfrac12\tr_2\ip{z}{R_+z}.
 \label{eq:second}
\end{align}
Here contraction is in the radial variable, conjugate-linear in the first argument. Indeed the first-order ground-space block of $W$ vanishes by angular averaging. Solving the complement equation to first order and substituting back into the ground block gives minus the compression of $W(H_0-\lambda_\alpha)^{-1}_{\perp}W$, where $H_0=D_X^*D_X$. Taking normalized spin trace is legitimate since the ground doublet stays degenerate. The Fourier coefficients of $W$ are $w/2,\bar w/2$, which gives the sum in \eqref{eq:second}. Time reversal exchanges the branches, and both Hermitian contractions have real trace. Omitting the negative angular sector would give half the coefficient.

With $u=T(wp_0)$, the axis-dependent $\alpha^2$ coefficient in \eqref{eq:second}, up to terms independent of the axes, and the entire $\alpha^3$ coefficient are respectively
\begin{align}
 &-\tfrac12\sum_{i,j}G_{ij}\ip{u}{B_i T B_j u},\label{eq:quad}\\
 &\phantom{-}\tfrac12\sum_{i,j,k}i\det[n_i\ n_j\ n_k]\,
                       \ip{u}{B_i T B_j T B_k u}.\label{eq:cubic}
\end{align}
The inverse expansion has signs $+$ for two $B$'s and $-$ for three. At order two the remaining terms involve only $D,p_\alpha,\lambda_\alpha$ and are axis-independent. At order three their cross terms contain just one spin generator and have zero trace. Thus \eqref{eq:cubic} retains both orders of each surviving word.

For $W_{ij}$ one gets $u=h_i+h_j$. Disjoint endpoint supports leave two self terms and two reversed mixed terms in \eqref{eq:quad}. Its only variable term is $-I_{ij}G_{ij}$, where $I_{ij}=\ip{h_i}{B_i T B_j h_j}$. A real $u$ gives equal real weights for a word and its reverse in \eqref{eq:cubic}; their triple products cancel. For $W_{\mathrm o}$ we get $u=h_1+i h_3$. Of words with distinct labels, only $123$ and $321$ remain. With $J=\ip{h_1}{B_1T B_2 T B_3 h_3}$ their radial weights are $+iJ$ and $-iJ$, and the corresponding spin traces are $+i\chi$ and $-i\chi$. They add rather than cancel. The result is
\begin{equation}
 [\alpha^3\delta^2] E_X(\delta W_{\mathrm o})=-J\chi .
 \label{eq:sign}
\end{equation}

These coefficients cannot vanish accidentally. The regular left and right homogeneous solutions of $L$ at zero are $\tan(t/2)$ and $\cot(t/2)$. Their Wronskian is $-2/\sin t$, so the inverse kernel relative to $\mathrm d\mu(s)=\sin s\dd s$ is
\[
 K(t,s)=\tfrac12\tan(\min(t,s)/2)\cot(\max(t,s)/2)>0.
\]
It gives $I_{ij}>0$ and, in the specified radial order,
\[
 J=\tfrac14
 \left(\int h_1B_1\tan(t/2)\dd\mu\right)
 \left(\int B_2\dd\mu\right)
 \left(\int B_3 h_3\cot(t/2)\dd\mu\right)>0.
\]
In the fourth potential the middle pulse enters through propagation. Neither endpoint of the load is supported there.

\section{Global recovery and the continuous lower bound}
For a reflection-even $W_{ij}$, \eqref{eq:R} removes the entire orientation term in the energy. Let $E_{ij}^{\mathrm{ref}}$ be the calibrated energy for the collinear reference with all Gram entries equal to one. Lemma~\ref{l:cl} and \eqref{eq:quad} give
\begin{align}
 E_X(\delta W_{ij})-E_{ij}^{\mathrm{ref}}
   &=\alpha^2\delta^2\big(I_{ij}(1-G_{ij})+r_{ij}(G)\big),
 & \norm{r_{ij}}_{C^1(\E)}&\le C(\alpha^2+\delta^2).
 \label{eq:evenr}
\end{align}
To see the strength of this remainder, subtract the reference at every parameter value. Dependence on $G$ disappears if either multiplier is zero. The scalar coefficient is even in both variables, and the $\alpha^2\delta^2$ term has just been computed. The remaining convergent series is divisible termwise by $\alpha^4\delta^2$ or $\alpha^2\delta^4$. Cauchy's inequalities on a smaller fixed complex Gram neighborhood give the same bound for the first derivatives, independently of rank.

Set $Q_{ij}(g)=1-(E_X(\delta W_{ij})-E_{ij}^{\mathrm{ref}})/(I_{ij}\alpha^2\delta^2)$. Equation~\eqref{eq:evenr} says that $Q(g)=g+r(g)$ with $\norm{Dr}_{\infty\to\infty}\le 1/2$ after reducing the common small rectangle. Integrating along a straight segment in the convex elliptope gives
\begin{equation}
 \tfrac12\norm{g-h}_\infty\le\norm{Q(g)-Q(h)}_\infty
                 \le\tfrac32\norm{g-h}_\infty.
 \label{eq:lip}
\end{equation}
Thus the three raw readings recover $G$ globally, not only at points with nonsingular Jacobian.

For the remaining load write
\begin{align}
 E_{G,\chi}(\delta W_{\mathrm o})
   &=A(G)-\alpha^3\delta^2\chi\,(J+r_{\mathrm o}(G)),\label{eq:odd}\\
 \norm{D_G A}&\le C\alpha^2\delta^2,\qquad
 \norm{r_{\mathrm o}}_{C^1(\E)}\le C(\alpha^2+\delta^2).\notag
\end{align}
The scalar derivative estimate follows as for \eqref{eq:evenr}. The top term begins at order three in $\alpha$, vanishes at zero load, is even in $\delta$, and has the leading coefficient in \eqref{eq:sign}. This determines that coefficient first for $G$ in the open positive-definite elliptope using its two orientations; analytic continuation gives it across the boundary. The odd $\alpha$ parity gives the stated improvement of two powers in the remainder. Reduce the rectangle so that $J+r_{\mathrm o}\ge J/2$. At fixed full-rank $G$, the two possible fourth readings thus differ by at least $J\alpha^3\delta^2|\chi|$. For a singular $G$ there is just one orbit and $\chi=0$; no sign has to be assigned there.

For completeness put $e=\norm{g-h}_\infty$, $k=|\chi-\psi|$ and $b=\norm{F(G,\chi)-F(H,\psi)}_\infty$. Equation \eqref{eq:lip} gives $\alpha^2\delta^2e\le 2b/\min I_{ij}$. Subtract \eqref{eq:odd} at the two points, keeping $\chi-\psi$ in the term with coefficient $J+r_{\mathrm o}(G)$. The other terms are at most $C(\alpha^2+\alpha^3)\delta^2 e$ since $|\psi|\le1$. This bounds $\alpha^3\delta^2 k$ by a constant times $b$. The opposite inequality follows directly from the same derivative bounds. This proves \eqref{eq:inv}.

The elliptope is a compact convex body of dimension three, with positive definite interior and singular boundary (moving away from the identity beyond a singular matrix makes a null direction negative). Radial projection from the identity identifies it with a closed three-ball. Two copies glued along their common boundary map continuously and bijectively onto $\M$ by appending $\pm\sqrt{\det G}$. This compact-to-Hausdorff bijection is a homeomorphism, so $\M$ is a three-sphere. Invariance of domain applied chartwise would make the image of a continuous injection $\M\to\R^3$ open. The image would also be nonempty and compact, an impossibility. Fewer coordinates can be padded with zeros.

Fixed ground energies are continuous by continuity of the closed energy forms in the axes (equivalently, by norm-resolvent continuity) and descend to the orbit space. A change in the real scalar load by $\epsilon$ in sup norm changes the ground energy by at most $\epsilon$ by the variational principle. Hence three deterministic adaptive queries for which each next load is continuous in earlier answers also have a continuous transcript, by induction. The same reasoning applies directly whenever the transcript itself is continuous. It says nothing about discontinuous policies in the noiseless model. This completes Theorem~\ref{t:four}.

\section{Errors of the physical axes}
The invariant estimate \eqref{eq:inv} is Lipschitz in weighted coordinates, not in an arbitrary Cartesian realization. We need its behavior at the two sheets' common boundary and, independently, a bound on the response of any admissible load.

\begin{lemma}[Lifting the two invariants]\label{l:lift}
For unit-column $X,Y$ with invariant differences $e,k$ as above,
\[
 \rho([X],[Y])\le3\sqrt e+2\sqrt k,
 \qquad \rho([X],[Y])^2\le13(e+k).
\]
\end{lemma}
\begin{proof}
For positive matrices including singular endpoints,
$\norm{\sqrt G-\sqrt H}_{\mathrm{op}}\le\sqrt{\norm{G-H}_{\mathrm{op}}}$.
Indeed the square root is order preserving by its integral representation with integrand $t^{-1/2}G(G+tI)^{-1}/\pi$. If $v=\norm{G-H}_{\mathrm{op}}$, then $H\le G+vI$ and $\sqrt{H}\le\sqrt{G+vI}\le\sqrt G+\sqrt v I$; interchange $G,H$ for the other bound. Write $X=U\sqrt G$ and $Y=Z\sqrt H$ with orthogonal polar extensions. When the nonzero determinants have the same sign, $UZ^\top$ is proper. If either determinant vanishes we can choose the corresponding extension to make it proper. Taking this alignment as a trial rotation gives
\[
 \rho\le\norm{\sqrt G-\sqrt H}_F\le\sqrt{3\norm{G-H}_{\mathrm{op}}}\le3\sqrt e.
\]
In the remaining case reflect $Y$ in a least left-singular direction. The result has the same Gram and the determinant sign of $X$. The Frobenius cost of the reflection is $2\sigma_{\min}(Y)$. Since $\norm Y_F^2=3$, its largest singular value is at least one and $\sigma_{\min}(Y)^2\le|\det Y|\le k$. The triangle inequality gives the first estimate and Cauchy--Schwarz the second.
\end{proof}

For the upper bound of Theorem~\ref{t:minimax}, take $\delta=d/M$ and collect four reported numbers $y$. Choose any $\widehat m\in\operatorname*{argmin}_{m\in\M}\norm{F(m)-y}_\infty$. The continuous residual attains its minimum on compact $\M$. The true orbit has residual at most $\eta$, so the exact four-vectors of truth and fit differ by at most $2\eta$. Equation \eqref{eq:inv} yields $\alpha^2 d^2e+\alpha^3d^2k\le C\eta$. Apply Lemma~\ref{l:lift} with $\alpha\le1$ and the diameter bound $2\sqrt3$ to obtain the upper half of \eqref{eq:risk}. This defines a mathematical estimator using the exact calibrated forward model, not a claim about computational cost.

\begin{lemma}[Uniform mirror response]\label{l:mirror}
For small $\alpha,d$, every real smooth $V$ with $\norm V_\infty\le d$ satisfies
\[
 |E_{G,\chi}(V)-E_{G,-\chi}(V)|\le C|\chi|\alpha^3d^2.
\]
\end{lemma}
\begin{proof}
For $d>0$ set $W=V/d$. Only its multiplication-operator norm enters the contour estimate; no derivatives of $W$ enter. Lemma~\ref{l:cl} gives uniform bounds on the top coefficient for $sW$ over $\norm W_\infty\le1$. It is divisible by $\alpha^3$. To extract two load powers one cannot use the half-turn symmetry of the four special probes for this general $W$.

At $s=0$ and real small $\alpha$, the auxiliary projection is $P=|p_\alpha\rangle\langle p_\alpha|\otimes I$ with the angular constant understood, also for complex $G$. The angular-zero block is scalar and independent of $G$, and at zero load the other sectors do not couple to it. The zero-load moment is $\lambda_\alpha P$. To differentiate it use $M_1(s)=P(s)\widetilde H(s)P(s)$, $P\widetilde H=\widetilde H P=\lambda_\alpha P$ at zero, and $P'P+PP'=P'$. This gives
\[
 M_1'(0)=PWP+\lambda_\alpha P'.
\]
Here $PWP=\langle p_\alpha,W p_\alpha\rangle P$ is scalar on the cluster. The derivative $P'$ has only off-diagonal blocks between $P$ and $1-P$, whose spatial partial traces vanish: in a spatial basis beginning with $p_\alpha$ neither block has a diagonal spatial entry. Thus the derivative contributes no top coefficient. The same holds for $M_1(0)$, and holomorphy extends both vanishings to complex $\alpha$. In the convergent bivariate series every top term now has at least three powers of $\alpha$ and two of $s$. The uniform contour bounds and Cauchy estimates bound the quotient on a smaller rectangle. Taking the difference in \eqref{eq:invar} at $s=d$ proves the result. The case $d=0$ follows directly.
\end{proof}

Let $0<u\le1/2$, $b=\sqrt{1-u^2}$ and choose the pair
\begin{equation}
 X_u=\begin{pmatrix}1&b&b\\0&u&0\\0&0&u\end{pmatrix},
 \qquad Y_u=\operatorname{diag}(1,1,-1)X_u.
 \label{eq:pair}
\end{equation}
Their Grams agree and their determinants are $\pm u^2$. For a mirror $Y=J'X$ the exact distance is $2\sigma_{\min}(X)$. In fact $QJ'$ ranges over the improper orthogonal matrices $R'$. In a left singular basis with $\Lambda=\operatorname{diag}(\sigma_i^2)$ the squared residual is $2\tr\Lambda(I-R')$. Every diagonal entry of $I-R'$ is nonnegative, and $\tr R'\le1$, since an improper orthogonal matrix in dimension three has an eigenvalue $-1$. The residual is therefore at least $4\sigma_{\min}^2$, attained by a least-direction reflection. For \eqref{eq:pair}, $X_uX_u^\top$ has eigenvalue $u^2$ in direction $(0,1,-1)$; the other two form a block with trace $3-u^2$ and determinant $u^2$. Its larger eigenvalue is at most $3$, so all three eigenvalues are at least $u^2/3$. In particular
\begin{equation}
 \rho([X_u],[Y_u])\ge 2u/\sqrt3 .
 \label{eq:sep}
\end{equation}
Figure~\ref{fig:orbits} separates the geometry of the orientation sheets from the metric of this mirror pair.
Thus a change only of order $u^2$ in the invariant orientation can correspond to order $u$ in the physical axis loss. No better uniform exponent than one half is available in the lift.

\newpage
By Lemma~\ref{l:mirror} the exact energies for this pair differ by at most $C_b\alpha^3 d^2u^2$ for \emph{every} allowed load, independent of its angular complexity. For $\eta>0$ set $u^2=\min\{1/4,2\eta/(C_b\alpha^3d^2)\}$. For every permitted $V$, the same answer rule is within $\eta$ of both energies:
\[
 V\longmapsto \tfrac12\big(E_{X_u}(V)+E_{Y_u}(V)\big).
\]
Coupling the random seeds yields identical adaptive transcripts and the same law of the returned orbit. By the triangle inequality one of the two expected losses is at least half of \eqref{eq:sep}. This proves the lower bound in \eqref{eq:risk}, including its saturation. At $\eta=0$ the lower bound is trivial and the four-query inverse is exact. This argument neither invokes continuity of the policy nor supposes that independent fluctuations average away.

\begin{figure}[!htbp]
\centering
\includegraphics[width=\linewidth]{art/orbit-slices.pdf}
\caption{Two slices of the orbit geometry. A: setting all off-diagonal Gram entries equal to $g$ gives $\chi=\pm(1-g)\sqrt{1+2g}$; the sheets meet at the singular endpoints of this slice. B: for the pair in~\eqref{eq:pair} the solid curve is $2\sigma_{\min}(X_u)$ and the dashed curve is the determinant difference. These are the aligned axis distance and the absolute difference of a single invariant, respectively, not simulated energy errors.}
\label{fig:orbits}
\end{figure}

\paragraph{Limits of the conclusion.}
The upper estimate charges only observations of the unknown frame. It assumes known geometry, pulse shapes, strength, energy zero and scalar loads, and does not give a certified optimizer or numerically certified smallness constants. The lower estimate bounds the \emph{entire} scalar potential: an unbounded radial background is not free. A reflected reading can test a sign when there is a positive chirality margin, but the two orientation sheets meet at $\chi=0$. The metric statement above does not give uniformly robust sign decisions with a fixed nonzero noise allowance. It does not treat general spatial connections, unknown pulse weights, or stochastic sample complexity.

\paragraph{A numerical cross-check.}
For the bump in Figure~\ref{fig:loads}, Green-kernel quadrature gives $J\simeq0.014538$. A separate finite-volume model with angular modes $|m|\le 2$ was run on the two orthonormal mirror frames using the four actual potentials. For $\alpha=0.08$ and $\delta=0.015$, subtract the fourth energy of the positive-determinant frame from that of its negative-determinant mirror. Dividing this signed difference by $2\alpha^3\delta^2$ gives $0.01412$, $0.01454$ and $0.01455$ on radial grids of $288$, $576$ and $864$ cells, respectively. The sampled peaks of $|\delta W_q|$ exceed $6$ on all three grids: $0.015$ is not a small-load certificate. These are illustrative discrete energies at one parameter choice, not continuum enclosures or a verification of the range of either theorem.

\clearpage
\section*{AI disclosure}
This contribution contains a mix of human-written and AI-generated text.
Mark Gladden directed the research at EQP AI, selected the problems, substantially developed performant research and validation methods, and oversaw the work. Astra models and generative AI assisted with mathematical derivations, literature analysis, critique, figures, and manuscript preparation. The results are presented with written proofs. No human proof verification or formalization is claimed.

\end{document}